\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newcommand{\leanrepository}{https://github.com/pedrotradacete/DominationRieszOperators}
\newcommand{\leanrevision}{22c597ac637f8f3fd923e635024641d1b8657e50}
\newcommand{\leanlink}[2]{\href{#1}{\texttt{#2}}}
\newcommand{\leanmark}{{\scriptsize\ensuremath{\boldsymbol{\forall}}}}
\DeclareRobustCommand{\leanref}[3]{%
  \nobreak\href{\leanrepository/blob/\leanrevision/#1.lean\#L#2}{%
    \textnormal{\leanmark\,\texttt{\detokenize{#3}}}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\re}{r_{\mathrm{ess}}}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\Lcal}{\mathcal L}
\newcommand{\one}{\mathbf 1}

\title{Domination by positive Riesz operators}

\author[Gl\"uck]{Jochen Gl\"uck}
\address[J.\ Gl\"uck]{University of Wuppertal, School of Mathematics and Natural Sciences, Gaußstr.\ 20, 42119 Wuppertal, Germany}
\email{glueck@uni-wuppertal.de}

\author[Krokor]{Phillip Krokor}
\address[P.\ Krokor]{University of Wuppertal, School of Mathematics and Natural Sciences, Gaußstr.\ 20, 42119 Wuppertal, Germany}
\email{krokor@uni-wuppertal.de}

\author[Pariente-Mart\'in]{Ra\'ul Enrique Pariente-Mart\'in}
\address[R.E.\ Pariente-Mart\'in]{Instituto de Ciencias Matem\'aticas (CSIC-UAM-UC3M-UCM)\\
Consejo Superior de Investigaciones Cient\'ificas\\
C/ Nicol\'as Cabrera, 13--15, Campus de Cantoblanco UAM\\
28049 Madrid, Spain.}
\email{raul.pariente@icmat.es}

\author[Tradacete]{Pedro Tradacete}
\address[P.\ Tradacete]{Instituto de Ciencias Matem\'aticas (CSIC-UAM-UC3M-UCM)\\
Consejo Superior de Investigaciones Cient\'ificas\\
C/ Nicol\'as Cabrera, 13--15, Campus de Cantoblanco UAM\\
28049 Madrid, Spain.}
\email{pedro.tradacete@icmat.es}

\date{}
\hypersetup{pdftitle={Domination by positive Riesz operators},pdfauthor={}}

\begin{document}
\begin{abstract}
We prove that if \(0\le S\le T\) are operators on a Banach lattice and \(T\)
is a Riesz operator, then \(S\) is a Riesz operator. The essential spectral
radius can increase under domination, so the case in which it vanishes
requires a separate argument. We give a finite covering estimate for the
third power of a dominated operator. Applied to powers of \(S\) and to the
finite-dimensional spectral subspaces of \(T\), it yields the result.
\end{abstract}
\maketitle

\section{Introduction}

Let \(E\) be a complex Banach lattice, and let \(\Lcal(E)\) and \(\Kcal(E)\)
denote its bounded and compact operators, respectively. The \emph{essential
spectral radius} of \(U\in\Lcal(E)\) is
\[
  \re(U)=r\bigl(U+\Kcal(E)\bigr),
\]
where the spectral radius on the right is taken in the Calkin algebra
\(\Lcal(E)/\Kcal(E)\). An operator \(U\) is \emph{Riesz} if \(\re(U)=0\).
For real Banach lattices we use the same definition after complexification.
The order \(0\le S\le T\) means that both \(S\) and \(T-S\) are positive.

Does a positive operator dominated by a Riesz operator inherit this
property? The question goes back at least to 1985. Koumba and Raubenheimer
\cite[\S1]{KoumbaRaubenheimer} record A.~W. Wickstead's recollection
that T.~T. West put the question to his doctoral student Ed Bach.
Bach spoke on it at the 1985 T\"ubingen conference in honour of
H.~H. Schaefer's sixtieth birthday. In 2000 Raubenheimer proved the
implication for AM-spaces and AL-spaces \cite[Thm.~3.3]{Raubenheimer}.
Troitsky explicitly recorded the general question as open in 2004
\cite{Troitsky}. It subsequently appeared as
Problem~8 in the survey of Flores, Hern\'andez and Tradacete
\cite{FloresHernandezTradacete}, who also credited Bach's talk.

\begin{theorem}\label{thm:main}
\leanref{DominationRiesz}{492}{isRiesz_of_dominated}\quad
\leanref{DominationRiesz}{631}{isRealRiesz_of_dominated}\newline
Let \(E\) be a Banach lattice and let \(0\le S\le T\) be bounded operators
on \(E\). If \(T\) is a Riesz operator, then \(S\) is a Riesz operator.
\end{theorem}

Aliprantis and Burkinshaw \cite{AliprantisBurkinshaw} proved that \(S^3\)
is compact whenever \(T\) is compact. In particular, if \(T^m\) is compact,
then \(S^{3m}\) is compact, since \(0\le S^m\le T^m\). De Pagter and Schep
\cite{dePagterSchep} gave an example with \(\re(S)>\re(T)\). They also
proved \(\re(S)\le\re(T)\) when \(S\) maps order intervals into relatively
norm-compact sets.

For \(0\le S\le T\) with \(\re(T)<r(T)\), a 1987 theorem of Caselles
on the peripheral spectrum \cite[Thm.~4.1]{Caselles} gives
\(\re(S)<r(T)\). In 1997 R\"abiger and Wolff
\cite[Thm.~3.1]{RaebigerWolff} extended this estimate to operators
satisfying \(|Sx|\le T|x|\) for all \(x\in E\). For a Riesz operator
\(T\) with \(r(T)>0\), this estimate leaves open whether \(\re(S)\)
vanishes. In 2008 Flores, Hern\'andez and Tradacete
\cite[Thm.~1.5]{FloresHernandezTradacetePowers} proved that if
\(0\le S\le T\) and \(T\) is strictly singular, then \(S^4\) is strictly
singular. Since every strictly singular operator is Riesz, this gives
\(\re(S)^4=\re(S^4)=0\), as observed by Tradacete
\cite[\S2]{Tradacete}.

Our argument uses three successive applications of a dominated operator.
The first brings the unit ball close to an order interval. On this interval
the second admits a finite net in a seminorm determined by the dual
lattice. The third converts that net into a norm covering. To apply the
estimate to \(S^n\), we choose the order intervals using a single spectral
projection of \(T\), so that the intervals can be kept fixed as \(n\)
varies.

\subsection*{Formalization}
The results of this paper have been formalized in Lean~4.35.0 using
\leanlink{https://github.com/leanprover-community/mathlib4}{Mathlib}~4.35.0
(commit~\leanlink{https://github.com/leanprover-community/mathlib4/commit/56a005855ea17e0b0958f73ec801ae140b0a1679}{56a005855ea1})
and the Banach lattice library
\leanlink{https://github.com/davidmunozlahoz/banlat}{BanLat}
(commit~\leanlink{https://github.com/davidmunozlahoz/banlat/commit/c1474816cdb0bcaef283a276be92dcf26a3dfb43}{c1474816cdb0}).
Each name marked with \textcolor{blue}{\leanmark} links to its declaration
at a fixed revision of the \leanlink{\leanrepository}{DominationRieszOperators}
repository.

\subsection*{Declaration on use of AI}
The proof of the main result was generated with GPT-6.3 Astra. The corresponding lean formalization was done with the assistance of GPT-6.2 Astra. We have verified the correctness of the proofs and formalization, and we are solely responsible for any errors or inaccuracies. We intend to process the proofs, explore related directions and provide a human-written version of the proofs in a future publication.

\section{A covering estimate for positive bilinear forms}

In this section \(K\) and \(L\) are compact Hausdorff spaces, and their
continuous function spaces are real. We call a bounded bilinear form
\(c\) on \(C(K)\times C(L)\) positive if \(c(f,g)\ge0\) whenever
\(f,g\ge0\). We write \(f\otimes g\) for the function
\((s,t)\mapsto f(s)g(t)\) on \(K\times L\), and \(B_X\) for the closed
unit ball of a normed space \(X\).

\begin{lemma}\label{lem:measure}
\leanref{DominationRiesz/Bilinear}{287}{existsUnique_representingMeasure}
Every positive bilinear form \(c\) on \(C(K)\times C(L)\) has a unique
positive regular Borel measure \(\gamma_c\) on \(K\times L\) such that
\[
  c(f,g)=\int_{K\times L} f\otimes g\,d\gamma_c .
\]
\leanref{DominationRiesz/Bilinear}{311}{representingMeasure_mono}
In particular, \(0\le a\le b\) implies \(\gamma_a\le\gamma_b\).
\end{lemma}

\begin{proof}
For a finite sum \(H=\sum_{i=1}^m f_i\otimes g_i\) we show that
\(\sum_i c(f_i,g_i)\) depends only on \(H\). Given \(\varepsilon>0\),
choose a partition of unity \(w_1,\ldots,w_p\) on \(K\) and points
\(s_1,\ldots,s_p\) such that
\(\|f_i-\sum_j f_i(s_j)w_j\|_\infty\le\varepsilon\) for all \(i\).
For example, take a finite open cover on each member of which every
\(f_i\) has oscillation less than \(\varepsilon\), and use a subordinate
partition of unity. By bilinearity,
\[
 \left|\sum_i c(f_i,g_i)-\sum_j c\bigl(w_j,H(s_j,\cdot)\bigr)\right|
 \le \varepsilon\|c\|\sum_i\|g_i\|_\infty .
\]
Positivity bounds the second sum in absolute value by
\(\sum_j c(w_j,\one)\|H\|_\infty=c(\one,\one)\|H\|_\infty\).
If \(H\ge0\), the second sum is nonnegative. Letting
\(\varepsilon\downarrow0\) gives a well-defined positive functional on the
finite sums, bounded in the uniform norm. These sums are uniformly dense
in \(C(K\times L)\) by Stone--Weierstrass. The extension is positive
(approximate \(H\ge0\) within \(\varepsilon\) and add
\(\varepsilon\one\)), so the Riesz representation theorem gives
\(\gamma_c\). Uniqueness follows from the same density. Applying the
construction to \(b-a\) gives the last assertion.
\end{proof}

The measure representation allows us to test domination on the square of
a sum of elementary tensors. The square is nonnegative, and its expansion
involves only values of \(b\) on pairs of continuous functions. This lets
us bring a finite-rank approximation of \(b\) into the estimate.

\begin{lemma}\label{lem:bilinear}
\leanref{DominationRiesz/Bilinear}{711}{bilinear_internalNet}
Suppose \(0\le a\le b\) are bounded bilinear forms on \(C(K)\times C(L)\).
Let \(k\) be a finite-rank bilinear form and set \(\eta=\|b-k\|\), with
the norm taken over the two unit balls. For every
\[
    t>2\sqrt{b(\one,\one)\,\eta}
\]
the set \(\{a(f,\cdot):f\in B_{C(K)}\}\) has a finite \(t\)-net in the
norm of \(C(L)^*\), with centres in the set itself.
\end{lemma}

\begin{proof}
Write \(k(f,g)=\sum_{\ell=1}^d\mu_\ell(f)\nu_\ell(g)\), with signed
measures \(\mu_\ell\) on \(K\) and \(\nu_\ell\) on \(L\), and put
\(\lambda=\sum_{\ell=1}^d|\mu_\ell|\). If the asserted net fails to exist,
successive choices give \(f_j\in B_{C(K)}\) such that the functionals
\(a(f_j,\cdot)\) are pairwise at distance greater than \(t\).
The functions \(f_j\) form a bounded sequence in \(L^2(\lambda)\).
Pass to a weakly convergent subsequence and relabel it. The differences
\(h_j=f_{2j}-f_{2j-1}\) are weakly null in \(L^2(\lambda)\) and
\(\|h_j\|_\infty\le2\). Choose \(g_j\in B_{C(L)}\) with
\(a(h_j,g_j)>t\).

For each fixed \(i,\ell\) we have \(\mu_\ell(h_i h_j)\to0\) as
\(j\to\infty\). Indeed, \(|d\mu_\ell/d\lambda|\le1\), so
\(h_i(d\mu_\ell/d\lambda)\) belongs to \(L^2(\lambda)\).
Passing to a further subsequence of the pairs
\((h_j,g_j)\), we may therefore arrange that
\begin{equation}\label{eq:cross}
  |\mu_\ell(h_i h_j)|\le 1/j
  \qquad (i<j,\ 1\le\ell\le d).
\end{equation}
Put \(H_N=N^{-1}\sum_{j=1}^N h_j\otimes g_j\) and write
\(\sigma=\gamma_a\) and \(\tau=\gamma_b\), so \(0\le\sigma\le\tau\) by
Lemma~\ref{lem:measure}. Since \(\int H_N\,d\sigma\) is the average of
the \(a(h_j,g_j)\), Cauchy--Schwarz gives
\begin{equation}\label{eq:secondmoment}
 t^2 < \left(\int H_N\,d\sigma\right)^2
 \le \sigma(K\times L)\int H_N^2\,d\sigma
 \le b(\one,\one)\int H_N^2\,d\tau .
\end{equation}
The integral on the right is
\[
  \frac1{N^2}\sum_{i,j=1}^N b(h_i h_j,g_i g_j).
\]
Replacing \(b\) by \(k\) changes this average by at most \(4\eta\), since
\(\|h_i h_j\|_\infty\le4\) and \(\|g_i g_j\|_\infty\le1\).
The average with \(k\) tends to zero. In fact, for each \(\ell\) the
diagonal contributes at most \(4\|\mu_\ell\|\|\nu_\ell\|/N\) in
absolute value. By \eqref{eq:cross} the off-diagonal contribution is at
most
\[
   \frac{2\|\nu_\ell\|}{N^2}
   \sum_{j=2}^N\frac{j-1}{j}
   \le \frac{2\|\nu_\ell\|}{N}.
\]
There are only finitely many \(\ell\). Taking the upper limit in
\eqref{eq:secondmoment} gives \(t^2\le4b(\one,\one)\eta\), as required.
\end{proof}

\section{From order intervals to norm coverings}

For a bounded subset \(M\) of a Banach space \(X\), let \(\chi_X(M)\)
be the infimum of all radii of finite coverings of \(M\) by balls in
\(X\). If \(X\) is a real Banach lattice, \(u\in X_+\) and
\(\phi\in X^*_+\), put
\[
 D_u=[-u,u],\qquad D_\phi=[-\phi,\phi],\qquad
 p_\phi(y)=\sup_{g\in D_\phi}|g(y)|.
\]

\begin{proposition}\label{prop:cube}
\leanref{DominationRiesz/Cube}{512}{cube_noncompactness_le}
Let \(0\le A\le B\) on a real Banach lattice \(X\), with \(\|B\|\le1\).
Suppose a finite-rank operator \(F\) satisfies
\(
 F(B_X)\subset D_u
\)
and
\(
 F^*(B_{X^*})\subset D_\phi.
\)
If \(\delta=\|B-F\|\), then
\begin{equation}\label{eq:cube}
 \chi_X(A^3 B_X)
 \le (1+2\|u\|)\delta+2\|u\|\|\phi\|\sqrt{\delta}.
\end{equation}
\end{proposition}

\begin{proof}
For \(x\in B_X\), positivity and the order bound on \(F\) give
\[
 |Ax|\le B|x|\le u+\big|(B-F)(|x|)\big|.
\]
The element \(z=(Ax\wedge u)\vee(-u)\) belongs to \(D_u\), and
\(|Ax-z|=(|Ax|-u)^+\). Thus \(\|Ax-z\|\le\delta\). Applying the same
argument to \(0\le A^*\le B^*\) gives the two inclusions
\begin{equation}\label{eq:intervals}
 A B_X\subset D_u+\delta B_X,\qquad
 A^* B_{X^*}\subset D_\phi+\delta B_{X^*}.
\end{equation}
The second yields, by duality,
\begin{equation}\label{eq:dual}
 \|Ay\|\le p_\phi(y)+\delta\|y\|\qquad(y\in X).
\end{equation}

We next cover \(A(D_u)\) in the seminorm \(p_\phi\). If \(u=0\) or
\(\phi=0\), then \(F=0\) and \(\|A^3\|\le\|B\|^3\le\delta\), proving
\eqref{eq:cube}. Otherwise the principal ideal
\(X_u=\{x: |x|\le c u\text{ for some }c\ge0\}\), with its order-unit
norm \(\inf\{c:|x|\le c u\}\), is lattice isometric to \(C(K)\) for
some compact \(K\), with \(u\) corresponding to \(\one\)
\cite[Ch.~II, \S7]{Schaefer}. Likewise \((X^*)_\phi\) is a \(C(L)\)
space with unit \(\phi\). Their unit balls are precisely \(D_u\) and
\(D_\phi\). On these two ideals consider the bilinear forms
\[
 a(z,g)=g(Az),\qquad b(z,g)=g(Bz),\qquad k(z,g)=g(Fz).
\]
Here \(0\le a\le b\) and \(k\) has finite rank. Set \(M=\|u\|\|\phi\|\).
In the order-unit norms we have
\[
 b(\one,\one)=\phi(Bu)\le M,\qquad \|b-k\|\le M\delta.
\]
Hence for every \(t>2M\sqrt\delta\), Lemma~\ref{lem:bilinear} gives
\(z_1,\ldots,z_m\in D_u\) such that for each \(z\in D_u\) there is
an \(i\) with \(p_\phi(A(z-z_i))\le t\).

Given \(x\in B_X\), use \eqref{eq:intervals} to choose \(z\in D_u\)
with \(\|Ax-z\|\le\delta\), and then choose \(i\) as above. Since
\(\|A\|\le1\), \eqref{eq:dual} gives
\begin{align*}
 \|A^3x-A^2z_i\|
 &\le \|A^2(Ax-z)\|+\|A(A(z-z_i))\|\\
 &\le \delta+p_\phi(A(z-z_i))+\delta\|A(z-z_i)\|\\
 &\le (1+2\|u\|)\delta+t .
\end{align*}
The finitely many \(A^2z_i\) are the desired centres. Letting
\(t\downarrow2M\sqrt\delta\) proves \eqref{eq:cube}.
\end{proof}

\section{Proof of the domination theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We may work on a complex Banach lattice \(E\) and write \(X\) for its
real part. After a common rescaling of \(S\) and \(T\), assume
\(\|T\|\le1\). Positivity gives \(0\le S^n\le T^n\) and
\(\|S^n\|\le\|T^n\|\le1\) for every \(n\ge1\).

Fix \(0<q<1\). Each nonzero spectral value of a Riesz operator is
isolated and has a finite-rank spectral projection, and these spectral
values can accumulate only at zero \cite[Thm.~3.14]{Dowson}. Let \(P\)
be the sum of the spectral projections for \(|\lambda|>q\), taking
\(P=0\) if this set is empty. The sum is finite. It commutes with \(T\)
and preserves \(X\), since complex conjugation interchanges the
projections for \(\lambda\) and \(\bar\lambda\). The restriction of \(T\)
to \((I-P)E\) has spectral radius at most \(q\). Thus for
\[
 F_n=T^nP=PT^n,\qquad d_n=\|T^n(I-P)\|,
\]
the spectral radius formula applied to \(T(I-P)\) gives
\begin{equation}\label{eq:tail}
 \limsup_{n\to\infty}d_n^{1/n}\le q .
\end{equation}

On \(X\), the sets \(P(B_X)\) and \(P^*(B_{X^*})\) lie in
finite-dimensional spaces and are norm bounded. Each is contained in an
order interval. Indeed, if the coordinates of the elements of such a set
in a basis \(v_1,\ldots,v_m\) are bounded in modulus by \(C\), then
\(C\sum_j|v_j|\) is an order bound. Choose \(u\in X_+\) and
\(\phi\in X^*_+\) in this way. Using both expressions for \(F_n\) and
the contractivity of \(T^n\), we obtain, on the real space,
\[
 F_n(B_X)\subset P(B_X)\subset D_u,\qquad
 F_n^*(B_{X^*})\subset P^*(B_{X^*})\subset D_\phi .
\]
The same \(u,\phi\) work for every \(n\) at this fixed \(q\).
Proposition~\ref{prop:cube} with \(A=S^n\), \(B=T^n\) and \(F=F_n\)
now gives a constant \(C_q\) such that
\begin{equation}\label{eq:realcover}
 \chi_X(S^{3n}B_X)\le C_q(d_n+\sqrt{d_n})\qquad(n\ge1).
\end{equation}
Here the norm of the error on \(X\) is at most \(d_n\).

If \(x+iy\in B_E\), then \(x,y\in B_X\). A finite covering of
\(S^{3n}B_X\) with centres \(w_j\) and radius \(t\) consequently gives
a covering of \(S^{3n}B_E\) with centres \(w_j+iw_k\) and radius \(2t\).
Nussbaum's formula \cite{Nussbaum} states that
\(\re(U)=\lim_{m\to\infty}\chi_E(U^m B_E)^{1/m}\).
Taking \(n\)-th roots in \eqref{eq:realcover} and using \eqref{eq:tail}
therefore gives
\[
 \re(S)^3
 =\lim_{n\to\infty}\chi_E(S^{3n}B_E)^{1/n}
 \le \max\{q,\sqrt q\}=\sqrt q .
\]
Letting \(q\downarrow0\) proves that \(S\) is Riesz.
\end{proof}

\end{document}